\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\area}{\operatorname{area}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\title{The maximum convex-hull area of a square-grid polyplet}
\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}

\begin{abstract}
For $n$ lattice unit squares connected through edges or corners, the largest convex-hull area is $n+\lfloor n^2/4\rfloor$. We prove a sharp coordinate-range bound for a king-grid spanning tree and combine it with the planar tree determinant bound. A bent diagonal staircase attains equality. The full extremal theorem, including an attaining construction for every number of cells, is formalized in Lean.
\end{abstract}
\maketitle
\section{Introduction}
The corresponding edge-connected hexagonal-cell problem has a sharp upper bound $\lceil n^2+14n/3\rceil/6$ in cell-area units, proved by bounding the centre hull and three widths through a spanning tree \cite{polyhexmax}. This provides a parallel to the centre-hull and joint-width approach used here.

Allowing square tiles to meet at a corner changes the convex-hull problem substantially. A diagonal step moves the set of cell centres in both coordinate directions at once. Long diagonal chains can therefore enclose more area than edge-connected arrangements with the same number of cells. The exact effect can be measured by a spanning tree in the king graph of the square lattice.

For edge-connected polyominoes, the maximum area is
\[
n+\frac12\left\lfloor\frac{n-1}{2}\right\rfloor
\left\lfloor\frac n2\right\rfloor,
\]
as recalled in the monograph's account~\cite{source}. Here corner contacts are allowed, and the corresponding maximum is $n+\lfloor n^2/4\rfloor$. The quadratic coefficient doubles from $1/8$ to $1/4$. An attaining arrangement consists of two diagonal runs meeting at a right angle.

The area of the hull of the cells is the area of the centre hull plus two coordinate widths and one. A determinant bound controls the first term. The main additional ingredient is a joint bound for the two widths. Bounding each width separately loses the interaction between the two diagonal directions and is not sharp enough. We prove the joint estimate by tracking four vertices through a tree growth order.

\section{Definitions and theorem}
A polyplet is a nonempty finite union of square-grid cells whose king adjacency graph is connected. This is a Euclidean square-grid problem; it is unrelated to polyplets in a hyperbolic tessellation.
\begin{theorem}
The maximum hull area of an $n$-cell polyplet is $n+\lfloor n^2/4\rfloor$ for every $n\ge1$.
\end{theorem}
Let $C$ be the lower-left corners of the cells, $K=\conv C$, and let $X,Y$ be its coordinate ranges. Minkowski addition of a unit square gives
\[\area(\conv P)=\area K+X+Y+1.\]
Put $N=n-1$. A king spanning tree has $a,b,c,e$ edges in the horizontal, vertical, diagonal and antidiagonal classes, respectively, with sum $N$.
\section{Geometric reduction}
The king graph has vertex set $\Z^2$ and joins two distinct vertices whenever both coordinate differences have absolute value at most one. Its eight step vectors form four unoriented classes. A finite connected vertex set admits a spanning tree, and rooting that tree gives an order in which each new vertex is attached to one earlier vertex. Extra adjacencies in the original polyplet are harmless; the proof uses only the chosen tree.

\begin{lemma}[Square addition]\label{squareadd}
For a nonempty compact convex set $K\subset\R^2$ with coordinate ranges $X,Y$,
\[
\area(K+[0,1]^2)=\area K+X+Y+1.
\]
\end{lemma}
\begin{proof}
Add the horizontal unit segment first. Horizontal slices are intervals, so Cavalieri's principle says that the area increases by the vertical range $Y$. This addition increases the horizontal range from $X$ to $X+1$. Adding the vertical unit segment therefore contributes $X+1$, proving the formula. The slice argument also applies to a point or segment.
\end{proof}
Since convexification commutes with adding a fixed convex cell, the cell hull is $\conv C+[0,1]^2$. Applying Lemma~\ref{squareadd} reduces the problem to the centre hull and its ranges.

For a connected tree with edge vectors $v_1,\ldots,v_N$, the planar tree determinant inequality~\cite{gori} is
\[
2\area(\conv C)\le \sum_{i<j}|\det(v_i,v_j)|.
\]
For king steps, horizontal and vertical directions have determinant one, either axial direction with a diagonal direction has determinant one, and the two diagonal directions have determinant two. Parallel pairs contribute zero. Thus the right side is exactly $ab+(a+b)(c+e)+2ce$.

\section{The joint range bound}
\begin{lemma}
For these counts, $X+Y\le N+\max(c,e)$.
\end{lemma}
\begin{proof}
For any four tree vertices $p,q,r,t$, put $J=x_q-x_p+y_t-y_r$. Induct on leaf growth, preserving three bounds: $J\le N+\max(c,e)$ always; $J\le N+c$ if $q=t$ or $p=r$; and $J\le N+e$ if $q=r$ or $p=t$.
They hold for one vertex. Add a leaf $\ell=q_0+v$ and replace each occurrence of $\ell$ in the quadruple by $q_0$. All equality conditions in the latter two bounds survive. The change in $J$ is $\lambda\cdot v$, where $\lambda=([\ell=q]-[\ell=p],[\ell=t]-[\ell=r])$.
If a coordinate of $\lambda$ is zero, this change is at most one, paid by the new edge. Otherwise the change can be two only when $v=\lambda$. For $\lambda=\pm(1,1)$ the quadruple has the diagonal equality condition and the old bound $N+c$ applies; a diagonal edge increments $c$, paying the second unit. For $\lambda=\pm(1,-1)$ the antidiagonal bound applies in the same way. When checking a conditional bound, a change of two with the opposite type cannot occur: the relevant repeated entries cancel a coordinate of $\lambda$. This proves the invariant. Choose the four vertices at the coordinate extrema.
\end{proof}
\section{Upper bound and construction}
The planar tree determinant inequality \cite{gori} gives
\[2\area K\le Q:=ab+(a+b)(c+e)+2ce.\]
We show $Q+2\max(c,e)\le2\lfloor(N+1)^2/4\rfloor$. By symmetry assume $c\ge e$ and put $r=a+b+e=N-c$. If $c\ge r$, then $c(a+b)\ge(a+b)^2+e(a+b)\ge ab+e(a+b)$, and hence
\[Q+2c\le2c(r+1)=2c(N+1-c)\le2\lfloor(N+1)^2/4\rfloor.\]
If $c<r$, then $2c\le N-1$. The identity $N^2-2Q=a^2+b^2+(c-e)^2\ge0$ gives
\[2(Q+2c)\le N^2+2N-2<4\lfloor(N+1)^2/4\rfloor+1.\]
Since both $Q+2c$ and $2\lfloor(N+1)^2/4\rfloor$ are integers, the desired bound follows. Combining this with the range lemma proves
\[\area(\conv P)\le N+1+\lfloor(N+1)^2/4\rfloor.\]
For attainment choose $c=\lceil N/2\rceil$, $e=\lfloor N/2\rfloor$ and centres
\[\{(i,i):0\le i\le c\}\cup\{(c+j,c-j):1\le j\le e\}.\]
Their hull has area $ce$, coordinate ranges $N$ and $c$, and the cell hull therefore has area $ce+N+c+1=n+\lfloor n^2/4\rfloor$ by the two parities of $n$. This completes the proof.
\section{The attaining family}
The construction can be drawn with lower-left cell corners on two diagonal runs. The first run has $c+1$ vertices, including the bend, and the second contributes $e$ more. There are therefore $c+e+1=n$ distinct cells. Consecutive cells meet at a corner, which proves king connectivity directly.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.65]
\foreach \x/\y in {0/0,1/1,2/2,3/3,4/4,5/3,6/2,7/1}{\filldraw[fill=blue!15] (\x,\y) rectangle +(1,1);}
\draw[dashed,thick] (0,0)--(4,4)--(7,1)--cycle;
\end{tikzpicture}
\caption{An attaining polyplet with eight cells. The dashed triangle is the hull of the lower-left cell corners.}
\end{figure}

The three extreme cell corners are $(0,0)$, $(c,c)$ and $(c+e,c-e)$. The absolute determinant of the last two vectors is $2ce$, giving centre-hull area $ce$. Their horizontal range is $c+e=N$ and their vertical range is $c$, because $c\ge e$. Square addition gives $ce+N+c+1$.

For completeness, if $n=2m+1$ then $c=e=m$, so $c(e+1)=m(m+1)=\lfloor n^2/4\rfloor$. If $n=2m$ then $c=m$, $e=m-1$, and $c(e+1)=m^2=n^2/4$. This verifies attainment in both parity classes, including $n=1$ and $n=2$ through their degenerate centre hulls.

The first maximum values are
\[
\begin{array}{c|rrrrrrrr}
n&1&2&3&4&5&6&7&8\\\hline
M(n)&1&3&5&8&11&15&19&24.
\end{array}
\]
These values are consequences of the theorem, and no enumeration of polyplets is used in the proof. The theorem supplies an attaining family but does not classify every equality case of the range invariant or every maximizing polyplet.

\section{Formal verification}
{\raggedright
The theorem \texttt{DiscreteGeometry.\allowbreak polyplet\_max} in \texttt{Item08Max.lean} states the universal upper bound and attainment for every $n\ge1$. The range invariant is \texttt{KingGrowth.\allowbreak quad\_bound}, the range conclusion is \texttt{KingGrowth.\allowbreak range\_sum\_le}, and the arithmetic step is \texttt{polyplet\_arith\_max}. The formal proof includes the geometric model and the attaining construction; it uses only the three standard Lean axioms. Enumeration is not a premise.
\par}
\section*{Research provenance}
Generative AI substantially assisted the mathematical exploration, manuscript
preparation and Lean formalization under the author's direction. The main
extremal theorem, including the upper bound and attainment, has been
mechanically verified in its stated lattice model and is registered in
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-19-000214\&version=1}{Palomar}.
Independent mathematical review is pending. The source collection is available
at \url{https://github.com/pragyaangaur/discrete-geometry} and its archived
snapshot at \href{https://doi.org/10.5281/zenodo.25339315}{10.5281/zenodo.25339315}.

\end{document}